\documentclass[11pt]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=1\fi
\usepackage[letterpaper,margin=1.05in,footskip=28pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,amssymb}
\usepackage{lmodern,booktabs,xcolor}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{ink}{HTML}{163952}
\definecolor{teal}{HTML}{00675B}
\definecolor{rust}{HTML}{983D21}
\hypersetup{pdftitle={The threshold of two for index coding and fractional Haemers bounds},pdfauthor={Joshua Nunley},
colorlinks=true,linkcolor=ink,citecolor=teal,urlcolor=teal}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\MA}{\operatorname{MAIS}}
\newcommand{\PM}{\beta_{\rm PM}}
\newcommand{\lin}{\beta_{\rm lin}}
\newcommand{\eps}{\varepsilon}

\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1}\enspace}
\begin{document}
\title{The threshold of two for index coding\\
and fractional Haemers bounds}
\author{Joshua Nunley}
\date{December 2026}
\maketitle
\begin{abstract}
For which fixed rational numbers $q$ can one decide whether the
optimal zero-error broadcast rate of an index coding graph is at
most $q$? With directed or undirected side information the answer
is exactly $q\le2$. For each $q>2$ the affirmative instances are
not even computably enumerable. This remains true for linear
broadcasts over any prescribed field, hence for fractional Haemers
bounds, and also when the field may vary. At three it suffices that
each receiver lacks at most four other messages, with symmetric
side information. Four is sharp.

We first change any nonnegative rational threshold to any rational target above
two on a directed graph. Counting inside broadcast fibers recovers
unrestricted codes in the limit. To impose symmetry we construct
paired column and row spaces at rate three and then reduce the
missing degree by splitting incidences. This transfers linear
witnesses forward and arbitrary codes backward. These two directions
suffice even when the polymatroid bound equals the target and all
field rates lie within an arbitrarily small tolerance of it. The
negative results above two rest on one published theorem, that a
finitely presented torsion-free sofic group can have an undecidable word
problem. The change of threshold uses no outside result.
\end{abstract}
\section{Exact comparison of an infimum}

For messages of length $t$, a target of $5/2$ allows roughly $2.5t$
broadcast symbols. A code of length $\lceil 2.5t\rceil+1$ for every $t$
would suffice. A separate proof that no block realizes equality would
leave this comparison unchanged. We ask whether the answer can be
decided from a finite side-information graph.

\lead{Model.}
Each vertex of a directed graph $G$ has an independent message and a
receiver demanding it. An arc $i\to j$ means receiver $i$ knows message
$j$. In an undirected graph both receivers know each other's messages
along each edge. We draw the \emph{missing graph} when describing
constructions. It has an arc or edge for each absent one between distinct
vertices. All degrees in our restrictions refer to missing information.

Messages range freely over a common finite alphabet of size $N\ge 2$,
possibly a whole block. A code is a function of the message tuple with
$M$ possible broadcasts. Agreement of the broadcast and the receiver's
side information must force agreement of its demand. Write
\[
   \beta(G)=\inf\log_N M .
\]
This equals the infimum of broadcast bits per message bit with binary
blocks. Indeed one can repeat a code $s$ times, restrict each input to
$2^{\lfloor s\log_2 N\rfloor}$ letters and send $\lceil s\log_2 M\rceil$
bits. Write $\beta_F(G)$ for the infimum of $\ell/t$ over linear
encoders from $t\ge1$ symbols per message to $\ell$ symbols over a
field $F$. Over infinite fields this is an algebraic parameter.
Let $\lin=\inf_F\beta_F$. On undirected graphs $\beta_F$ is the
fractional Haemers bound of the \emph{side-information graph} itself
\cite{BC,GanzField}. Section~\ref{sec:extract} recalls why prime fields
of positive characteristic suffice for $\lin$. We use $B$ for any of
$\beta,\beta_F,\lin$.

Write $\MA$ for the maximum order of an induced acyclic subgraph. In
the undirected case count each edge as a directed two-cycle, so $\MA$
is the independence number. Write $\PM$ for the polymatroid lower
bound of Section~\ref{sec:extract}. A set is computably enumerable
(c.e.) if an algorithm can halt precisely on its members. On a promise
we impose no requirement outside it.

\begin{theorem}[Dichotomy]\label{th:main}
For directed and for undirected graphs, and for each $B$, the
comparison $B(G)\le q$ at a fixed rational $q$ is decidable for
$q\le2$. For $q>2$ its affirmative set is not c.e.

More precisely, fix $q>2$ and $\eps>0$. Even under the promise
\begin{equation}\label{eq:promise}
 \MA=\lfloor q\rfloor,\qquad
 q=\PM\le\beta\le\beta_F\le q+\eps
 \quad\text{for every field }F,
\end{equation}
no c.e.\ set contains every graph with $\beta_F=q$ for all $F$ and
excludes every graph with $\beta>q$. At $q=3$ this holds on undirected
graphs of maximum missing degree at most four. On undirected graphs
of maximum missing degree at most three, equality and weak comparison
at three are both decidable.
\end{theorem}

Consequently even testing equality to $q>2$ fails to be c.e.\ on the
promise. The separator statement also applies to the infimum of
$\beta_F$ over any fixed nonempty collection of fields. It provides
no positive lower bound on the excess in the negative cases and no
classification of Shannon capacity.

\begin{theorem}[Change of threshold]\label{th:transfer}
Fix a rational $q>2$. Given a directed graph $G$ and rational $r\ge0$,
one can effectively construct a directed graph $H$ and an undirected
graph $S$ such that $\PM(H),\PM(S)\ge q$ and
\begin{align*}
 B(H)=q &\ \Longleftrightarrow\ B(G)\le r
    && (B=\beta,\beta_F,\lin),\\
 B(S)=q &\ \Longleftrightarrow\ B(G)\le r
    && (B=\beta_F,\lin),\\
 \beta(S)=q &\ \Longrightarrow\ \beta(G)\le r .
\end{align*}
The graphs are independent of the field. For any prescribed positive
rational tolerance we may require both acyclic bounds to be $\lfloor q\rfloor$
and all field rates of both outputs to be within that tolerance of $q$.
At $q=3$ the maximum missing degree of $S$ is at most four.
\end{theorem}

\lead{Dependence on prior results.}
Every nonenumerability claim here, namely Theorem~\ref{th:main} for
$q>2$ and Corollary~\ref{cor:optimal}, uses one external theorem. It
is the theorem of K\"uhne and Yashfe \cite[Theorem~2.11]{KY} that some
finitely presented, torsion-free sofic group has an undecidable word
problem. Theorem~\ref{th:transfer}, the decidable cases and
Corollary~\ref{cor:strict} do not use it.

The working manuscript \cite[Extension 10A]{AN} gives directed
inseparability at each integer $k\ge6$ with tolerance one. Our
instances at six and the outline of the proof that they work are from
there. That manuscript has not been refereed, so
Section~\ref{sec:source} gives a complete proof. A second family in
\cite{AN}, with $\beta=71$ throughout, gives the case $q=71$ of
Corollary~\ref{cor:optimal}. In its place we use the explicit graph of
Section~\ref{sec:gap}, found by the method of
\cite[Appendix~A.3]{AN}. Theorem~\ref{th:transfer} has a direct
coding proof, including the threshold case of the integer unicast
conversion in \cite[Eq.~(10b)]{AN}.

Ganz \cite[Theorem 1.5]{Ganz} proves directed inseparability at three
with $\lin>3$ on the negative side and additional sparsity conditions.
See also his linear construction \cite{GanzLinear}. Here the negative
side rules out all unrestricted codes at the target, including with
symmetric side information. Applying Theorem~\ref{th:transfer} with
$r=3$ to that family gives a second route, through an unrefereed
preprint, to the failure of enumerability of $\beta_F\le q$ for each
finite $F$ and of $\lin\le q$, on directed and on undirected graphs.
It says nothing about $\beta$. Chen \cite[Theorem~9]{Chen} treats the
opposite, strict comparison. Whether the rate of a supplied code can
be improved is c.e.-complete. The endpoint at two is the alignment
criterion \cite{MCJ,Jafar}. Exact finite-alphabet feasibility, as in
\cite{Li,Ganz}, has different quantifiers.

\lead{How the rates change.}
A step from $2(m-1)$ to $m$ reserves one whole unit and scales the old
problem by $1/2$. A step from $a+2$ to $2+a/b$ reserves $2-2/b$ units
and scales it by $1/b$. For example the undirected route to $7/3$ is
\[
 6 \xrightarrow{\text{halve}} 4
   \xrightarrow{\text{halve}} 3
   \xrightarrow{\text{impose symmetry}}3
   \xrightarrow{\text{thirds}} 7/3 .
\]
Forcing a scaled polymatroid on the original messages would recover
only a linear-programming bound. Section~\ref{sec:extract} extracts
actual codes. The forward steps on directed graphs use local injectivity
of arbitrary encoders. Section~\ref{sec:sym} uses a linear witness to
impose symmetry. An unrestricted forward step there remains open
for this construction.

\section{Recovering a code from a scaled set of messages}\label{sec:extract}

Intermediate instances may be groupcast. Write $(i;J)$ for a receiver
demanding $i$, missing the other messages in $J$ and knowing all remaining
messages. Here $i\notin J$. A message may have several requests. We
assume each has at least one, so adding any trivial request $(i;\varnothing)$
is harmless. All sets of messages are finite. In arguments of functions
a comma denotes union and a message denotes its singleton.

\subsection{The polymatroid test}

On a message set $D$, call $g$ feasible if it is increasing, submodular,
zero on the empty set, one on singletons and satisfies
\[
 g(i\mid J):=g(i,J)-g(J)=1\qquad\text{for every request }(i;J).
\]
Then $\PM$ is the minimum of $g(D)$. Equivalently put
$h(S)=|S|+g(D\setminus S)-g(D)$. This involution exchanges feasibility
with normalized increasing submodularity, singleton bounds $h(i)\le 1$
and zero conditional increments at each demand given its known set.
Indeed the two complementary increments sum to one, and every message
is demanded. This is the storage convention in \cite{AN}. The feasible
region is compact with rational defining inequalities.

If the messages in a list can be ordered so that each has a request
missing all its predecessors, the list has rank equal to its length.
For single unicast these are precisely the acyclic sets up to ordering.
We will prove
\[
       \MA\le\PM\le \beta\le\lin\le\beta_F.
\]
For a linear code, assign to each message the column space of its
encoding block. The normalized rank of a list is the dimension of the
sum divided by the message width. A demand has unit increment exactly
when its block has full rank and meets the sum of the interfering
spaces trivially.

\lead{Field conventions.}
Equivalently, give each message $i$ an $\ell\times t$ column block
$X_i$ and each request $(i;J)$ a $t\times\ell$ row block $D$ with
$DX_i=I$ and $DX_j=0$ for $j\in J$. Indeed disjointness of the
desired and interfering spaces lets us extend the inverse on the
desired block by zero on the interference and then to the ambient
space. Conversely broadcast the sum of the column contributions.
One may allow $DX_i$ merely invertible and normalize the row.
In single unicast stacking the rows and concatenating the columns
gives a block matrix of rank at most $\ell$ with identity diagonal
and zeros on missing arcs. Rank factorization reverses the step.
This is the representation used for the fractional Haemers bound
\cite{BC,GanzField}.

We recall the specialization argument of
\cite[Lemma~3.2 and Proposition~7.3]{GanzField}. A fit over a field
extension descends to its base field up to common repetition. Form
the finitely generated algebra over the base field generated by all
entries of normalized blocks. A maximal ideal gives a residue field
finite over the base field by Zariski's lemma. The equations survive
reduction. Restricting scalars replaces each coefficient by its
multiplication matrix, scaling both lengths by the extension degree.
Consequently $\beta_F$ depends only on the characteristic. Moreover a
rational fit reduces modulo every prime avoiding its denominators.
Thus $\lin$ is unchanged on restricting to positive prime fields and
$\beta\le\lin$, even when the field or characteristic varies with
the accuracy. None of these facts requires one field attaining the infimum.

\subsection{Unrestricted codes and uniform counting estimates}

A storage set $S$ is a set of message tuples on which each receiver's
known coordinates determine its demand. With $n=|D|$ the exact relation is
\begin{equation}\label{eq:storage}
       \beta=n-\sup_{N,S}\log_N |S|.
\end{equation}
This is the storage duality of \cite{Maz,AK}, in the form used in
\cite{AN}. A largest fiber of a broadcast has at least $N^n/M$ tuples.
Conversely, identify the alphabet with a cyclic group and take $s$
independent copies of $S$. A uniform translate covers each tuple with
probability $p=(|S|/N^n)^s$. Taking $\lceil(1+sn\log N)/p\rceil$
independent translates leaves fewer than one uncovered tuple in
expectation. Send the index of a covering translate and decode by
subtracting the translation. Let $s$ tend to infinity. This proves
\eqref{eq:storage} for any list of requests.

We need uniform estimates on \emph{every} represented value of a
projection. Write $S_A$ for projection on $A$, and let $L(A,C)$ be
the maximum number of extensions from a value on $A$ to one on
$A\cup C$ in $S$.

\begin{lemma}\label{lem:regular}
If $\beta\le u$, there are storage sets with alphabets $N=p^m$,
$m\to\infty$, $p>m$, such that
\[
 |S|\ge N^{n-u-2/m},\qquad
 |S_A|L(A,C)\le p^3 |S_{A\cup C}|\quad(A,C\subseteq D).
\]
\end{lemma}
\begin{proof}
Choose a storage set of exponent at least $n-u-1/m$ on an alphabet
of size $p$. By repetition take $p>\max\{m,(mn+1)^{2^n}\}$.
Form the $m$-fold power $S^0$. Color each word by the list, over
all $A$, of the integer parts of the base-$p$ logarithms of the
sizes of its projection fibers in $S^0$. There are at most
$(mn+1)^{2^n}$ colors. Keep a largest class $S$.

For each $A$, all original fibers represented in $S_A$ have size in
$[w_A,pw_A)$ for some $w_A$. The disjoint original fibers give
$|S_A|w_A\le |S^0|\le p|S|$. A single original $A$-fiber contains
at most $pw_A/w_{A\cup C}$ represented finer fibers. Finally
$|S|\le |S_{A\cup C}|p w_{A\cup C}$. Multiplication proves the bound.
\end{proof}

Pass to a subsequence with $h(A)=\lim\log_N |S_A|$ for every $A$.
The lemma applied at $A\cap C$ bounds
$|S_{A\cup C}|$ by $p^3|S_A||S_C|/|S_{A\cap C}|$, since every value
on $A$ has no more extensions to $A\cup C$ than its restriction
has to $C$. Thus $h$ is submodular. Each known set determines the
demand, and $h$ has the other storage properties. Consequently
\begin{equation}\label{eq:g}
       g(A)=|A|+h(D\setminus A)-h(D)
\end{equation}
is feasible with $g(D)\le u$. This proves the remaining lower bound.

\subsection{Extraction}

Let the original instance $G$ have messages $I$. In a new instance
$P$ on $D$ designate distinct messages $A_i$ for $i\in I$ and a
set $T$ disjoint from these representatives. Write $A_J=\{A_j:j\in J\}$.

\begin{lemma}[Extraction]\label{lem:extract}
Let $k\ge0$ and $0<e\le1$. Suppose every feasible $g$ for $P$
of total at most $u$ satisfies
\begin{align}
  g(A_I\mid T)&\le e k, \label{eq:size}\\
  g(A_i\mid T,A_J)&\ge e \qquad ((i;J)\text{ in }G).
       \label{eq:decode}
\end{align}
For the linear conclusions also suppose $g(A_i\mid T)=e$ for every $i$.
Then $B(P)\le u$ implies $B(G)\le k$ for the corresponding objective.
\end{lemma}

\begin{proof}
\emph{Unrestricted codes.}
Use the sets of Lemma~\ref{lem:regular} and the resulting $g$.
Fix $K=D\setminus (T\cup A_I)$ at a value with the most extensions
to $K\cup A_I$. Keep the distinct projected tuples on $A_I$ over
this value in a set $W$. By \eqref{eq:g} and \eqref{eq:size},
\[
 |W|\ge \frac{|S_{K\cup A_I}|}{|S_K|}
     =N^{|I|-g(A_I\mid T)+o(1)}
     \ge N^{|I|-ek-o(1)} .
\]
For an old receiver let $R=I\setminus(\{i\}\cup J)$. Given any
represented value on $A_R$, the number of possible letters of $A_i$
in $W$ is at most
\[
 L(K\cup A_R,\{A_i\})
 \le N^{h(A_i\mid K,A_R)+o(1)}
 = N^{1-g(A_i\mid T,A_J)+o(1)}
 \le N^{1-e+o(1)} .
\]
The bounds are simultaneous since the list of requests is finite.

Fix $0<\delta<e$. Write the alphabet as $Y\times Z$ with
$|Y|=p^{\lfloor m(e-\delta)\rfloor}$. At each coordinate independently
choose the graph of a uniform random function $Y\to Z$. Keep a word
if all its letters lie on their graphs and, for every request, all
distinct alternatives at the demand given the same known letters lie
off that graph. Conditional on a word lying on the graphs, an alternative
has probability zero of lying there if its first component agrees,
and $1/|Z|$ otherwise. The union bound over requests and alternatives
is $N^{-\delta+o(1)}$. Hence some choice keeps at least
$|W|/(2|Z|^{|I|})$ words for large $m$. Projection to the first
components is injective coordinate by coordinate on the graphs. The
retained words give a storage set for $G$ over $Y$.
Equation~\eqref{eq:storage} yields $\beta(G)\le ek/(e-\delta)$.
Let $\delta$ decrease to zero.

\emph{Linear codes.}
Take a sequence of codes of widths $t\to\infty$ with rates at most
$u+o(1)$, repeating if necessary, and pass to limiting normalized
column ranks. The fields may vary for $\lin$. At each width quotient
by the span of $T$. In the quotient the representative spaces have
dimensions $et+o(t)$ and joint dimension at most $ekt+o(t)$. For each
request the desired space meets the sum of the interfering spaces in
dimension $o(t)$ by \eqref{eq:decode}. Within each desired space
take a complement to the sum of its finitely many bad intersections.
Shrinking the interferers can only help.

More explicitly, fix $s>k$ and choose $\delta>0$ so that
$2\delta<e$ and $\delta(1+2s)\le (s-k)e$. Eventually each image has
dimension at least $(e-\delta)t$, its sum of intersection dimensions
is at most $\delta t$, and the joint span has dimension at most
$(ke+\delta)t$. We can trim each complement to the same positive
integer width $\lceil(e-2\delta)t\rceil$. Summing the embedded vectors
gives exact decoding at cost at most
$(ke+\delta)/(e-2\delta)\le s$. Let $s$ decrease to $k$.
This works over the original fields throughout.
\end{proof}

This argument carries more information than feasibility of a rescaled
polymatroid. The deletion of private variation plays a role similar to
tightening an almost-entropic function \cite[Theorem~1 and Corollary~2]{MC}.
Here all selections take place in finite storage sets.

\section{Local injectivity and the passage to single unicast}
\label{sec:frames}

Call an acyclic $k$-tuple a \emph{frame}. With every message outside a
frame fixed, any encoder is injective on the frame. Indeed one can decode
in reverse order of the list used in Section~\ref{sec:extract}. We will
use a separate frame through each message, with overlap allowed.

\begin{lemma}[Integer conversion {\cite[Eq.~(10b)]{AN}}]\label{lem:convert}
For a nonempty groupcast instance $G$ and integer $k\ge2$, one can
effectively produce a single-unicast graph $D_k(G)$ in which every
message lies in a specified frame of size $k$, with
\[
 B(D_k(G))\le\max\{k,B(G)\},\qquad
 B(D_k(G))=k\ \Longrightarrow\ B(G)\le k .
\]
\end{lemma}
\begin{proof}
We give the argument to specify the frames and the nonlinear upper
bound. Use the auxiliary receivers of \cite{MCJ,AN}. Replace each
message $i$ by a bundle $X_i$ of clones, one per request, and add
$k-1$ auxiliary messages $Z_i$. A clone knows its siblings, all
auxiliaries and the bundles for its old known set. An auxiliary knows
everything outside $X_i\cup Z_i$ and nothing inside it. One clone
and all its own auxiliaries form a frame. Extra clones with trivial
old requests are allowed.

At total rank at most $k$, the auxiliaries force $g(X_i)\le1$ since
each adds one unit with the entire rest of its bundle missing.
Consequently every nonempty subset of $X_i$ has rank one. In any
union any one clone may replace the bundle, by diminishing increments.
Choose one representative per bundle. Every old request has unit
increment on the representatives. Lemma~\ref{lem:extract} with
$T=\varnothing$ and $e=1$ proves the implication.

For linear codes of width $t$, apply the old encoder to the sums of the
clones in each bundle. Pad the output to at least $kt$ coordinates.
Add the contributions of $Z_i$, injected into a complement to the
$t$-dimensional image of old message $i$. A clone can subtract the
auxiliaries, use its old decoder and subtract siblings. An auxiliary
can subtract all other bundles and separate its entire auxiliary list.
This works independently for every field and width.

For arbitrary codes let the old alphabet have size $N$, make it cyclic
and let the old encoder have $M$ possible outputs. Embed its output
injectively into a cyclic group of size
\[
        L=(2|I|+1)\max\{M,N^k\},
\]
where $I$ is the old message set. As before encode the bundle sums.
Add one table value per $i$, indexed by the entire auxiliary tuple
$Z_i$. Choose all table entries independently and uniformly in the
output group. Clones still decode. For an auxiliary at a fixed input,
there are fewer than $N^{k-1}$ wrong tuples for its own bundle of
auxiliaries and at most $N$ possible clone sums there. Each such pair
passes the broadcast test with probability $1/L$. By a union bound
over $i$ and averaging, some tables work for at least half the input
tuples simultaneously for all auxiliaries. Within that good set a
largest broadcast fiber is a storage set of density at least $1/(2L)$.
Use \eqref{eq:storage} and take $N$ arbitrarily large by repetition.
\end{proof}

\subsection{A common construction for the two changes of scale}

We describe once how to evaluate the new encoders. The old graph is
prepared by Lemma~\ref{lem:convert} at its threshold $k$, so each $i$
has a frame of size $k$. Fix a field $F$ and write each old message as
a block of $t$ symbols. For unrestricted codes use binary blocks and
$F=\mathbb F_2$. Let $x_i$ be the $i$th coordinate space of the
\emph{input} to the old encoder $f$. For new width $bt$ we measure
dimensions in units of $bt$, writing $e=1/b$. Thus $\dim x_i=e$.
Add two exterior spaces $P,Q$ of dimension $1-e$ each, in direct sum
with the input. A frame's coordinate spaces span a space $R_i$ of
dimension $ke$.

Assign to each new message an injective linear map onto a unit space
in the resulting large direct sum. Form the sum of the contributions
and broadcast
\begin{equation}\label{eq:lift}
              \big(\text{exterior part of the sum},\
                     f(\text{old input part of the sum})\big).
\end{equation}
The cost for an old code of rate $s$ is $2-2e+es$.
The output encoder is linear whenever $f$ is linear.

There are two kinds of receivers.
\begin{itemize}
\item For a local receiver all unknown contributions, including its own,
lie in $P+Q+R_i$ for some $i$. If side information and broadcasts
agree, the two old inputs agree outside this frame. Frame injectivity
and the exterior broadcast give equality of the complete sums. Thus it
suffices to arrange that the desired space meets the sum of its
interferers trivially within this one space.
\item For each old $(i;J)$ ask for a new message $B_i$ with $A_J$
missing, using
\[
           A_i=P+x_i,\qquad B_i=Q+x_i .
\]
Here and below we also use message names for their spaces. Only the
old coordinates in $\{i\}\cup J$ can vary. The old decoder gives
coordinate $i$ of the sum, so the $x_i$ component of $B_i$ agrees.
Its $Q$ component agrees by the exterior broadcast, since all the
missing $A_j$ use $P$. These receivers need no common frame.
\end{itemize}

The corresponding lower-bound calculation is also shared. Suppose a
set $T$ of anchors satisfies
\begin{equation}\label{eq:common}
 g(T)=2-2e,\qquad
 g(A_i\mid T)=e,\qquad g(B_i\mid T,A_i)=0 .
\end{equation}
If $J\ne\varnothing$ then $g(T\mid A_J)\le1-e$ by using one member
of $J$. Therefore
\[
  1=g(B_i\mid A_J)
       \le g(T\mid A_J)+g(A_i\mid T,A_J)
       \le 1-e+e .
\]
This proves \eqref{eq:decode}, also immediate for $J=\varnothing$.
At total at most $2-2e+ek$, condition \eqref{eq:size} follows as
well. The rest of the proof constructs local requests forcing
\eqref{eq:common} and verifies that their spaces fit inside the frames.

\section{Dividing the original rate by two}\label{sec:integer}

\begin{proposition}\label{prop:int}
For integer $m\ge3$ put $k=2(m-1)$. From a nonempty instance $G$
one can construct a single-unicast graph $H$ with a frame of size $m$
through every message, satisfying
\[
 m\le B(H)\le m+\tfrac12(B(G)-k)_+,\qquad
 B(H)=m\ \Longleftrightarrow\ B(G)\le k .
\]
\end{proposition}
\begin{proof}
Prepare $G$ using $D_k$. Take $b=2$, so the frame space has dimension
$m-1$ in new units. Use one shared anchor $U$ and set $T=\{U\}$.
We will impose bounds of the form $g(S)\le2$. For each such test add
$m-2$ new messages, each missing $S$ and all the others in that test.
At total at most $m$ these requests imply the bound. Conversely
whenever the span on $S$ has dimension at most two in a local space
of dimension $m$, the test messages can use mutually independent
units complementary to it. Distinct tests can reuse dimensions.

\lead{A local test.}
For two messages $X,B$ introduce private $V,W,D,Y$. Require
\begin{align}
 g(U,V,W)&=3,\qquad g(D\mid U,V)=g(D\mid U,W)=1, \label{eq:diagonal}\\
 g(U,V,X,B)&\le2,\qquad g(U,W,Y)\le2, \notag\\
 g(X,D,Y)&\le2,\qquad g(U,X,B,Y)\le2. \notag
\end{align}
The triple uses requests missing predecessors. Each displayed unit
increment uses one request. Include trivial requests as needed.
By the first two lines $X,B$ are in the closure of $U,V$ and $Y$ is
in that of $U,W$. Here a message is in the closure if adding it has
zero increment. Thus
\[
  g(X,B,Y\mid U)=g(X,B\mid U)+g(Y\mid U).
\]
Indeed the difference between the sum and the left side is nonnegative
and can only increase when the two lists are enlarged to include $V$
and $W$ respectively, where it vanishes. Also $D$ adds a unit to both
$U,X$ and $U,Y$. Each of $D,X$ and $D,Y$ has rank two, so by the
third line these pairs span each other. Adjoining $U$ and subtracting
the unit from $D$ gives $g(X\mid U)=g(Y\mid U)$. We obtain
\begin{equation}\label{eq:half}
              g(X,B\mid U)+g(X\mid U)\le1 .
\end{equation}

\lead{Forcing half a unit.}
For each old $i$ apply this test to $A_i,B_i$ and separately to $C_i$
with a fresh companion. Require $g(A_i\mid C_i)=1$. Then
\[
  1\le g(A_i,C_i\mid U)\le g(A_i\mid U)+g(C_i\mid U)\le1.
\]
Both increments on the right are $1/2$. Applying \eqref{eq:half} again
gives $g(B_i\mid U,A_i)=0$. This proves \eqref{eq:common}. Include
the old request simulations of Section~\ref{sec:frames}. Extraction
now gives the converse for this groupcast instance.

\lead{Realization.}
Use \eqref{eq:lift}. Put $U=P+Q$, choose $c_i$ a different coordinate
of the frame through $i$, and take $C_i=Q+c_i$ with companion $P+c_i$.
In each test write $X=P_0+x$ for $P_0$ one of $P,Q$ and
$x$ one of $x_i,c_i$. Inside $R_i$ choose disjoint unit spaces $V,W$
with $x\subset V$. This is possible even for $m=3$. For an isomorphism
$\phi:V\to W$ take $D$ its graph and put $Y=P_0+\phi(x)$.
The graph meets each summand trivially. We have $Y\subseteq X+D$
and $U+X+B+Y\subseteq U+x+\phi(x)$ of dimension two.
The remaining bounds and independence of $A_i,C_i$ follow from the
direct sums. All tests extend inside their own frame. The rate formula
and Lemma~\ref{lem:convert}, applied finally at $m$, give the claim.
\end{proof}

\section{Reaching every fraction between two and three}\label{sec:frac}

Fix coprime integers $1\le a<b$. Throughout this section set
\[
 q=2+a/b,\qquad e=1/b,\qquad k=a+2.
\]
The local dimension in Section~\ref{sec:frames} is now exactly
$2-2e+ke=q$. We first explain how receivers can test ranks at a
resolution of $1/b$ even though the available spare fraction is $a/b$.

\subsection{Rank bounds from walks}

A \emph{cap} of size $x$ on a nonempty list $S$ is a collection of fresh
messages and requests with the following two properties.
\begin{enumerate}
\item At total rank $q-\delta$ with $\delta\ge0$, the requests force
$g(S)\le 1+x-\delta$.
\item In a local linear space of dimension $q$, the construction extends
any assignment of units to $S$ with span of dimension at most $1+x$.
\end{enumerate}
All dimensions are multiples of $e$ in the constructions. Each
new message has just one request, and no request is imposed on the
members of $S$. The cap $a/b$ is available immediately. Use one fresh
demand missing $S$ and place its space in a complement.

\begin{lemma}[Cap composition]\label{lem:cap}
Suppose caps $x,y,w$ are available. For an integer $\ell\ge0$ put
$z=\ell w$ and $r=x+y+z-1$. If $0\le r\le\min(x,y)$, a cap $r$
is available.
\end{lemma}
\begin{proof}
Add units $L,R$ and impose caps $x,y$ on $(S,L)$ and $(S,R)$
respectively. Starting at $W_0=L$, take $\ell$ steps to fresh units
$W_1,\ldots,W_\ell$, with cap $w$ on each consecutive pair. Require
$g(R\mid W_\ell)=1$ by the request of $R$. Give unused positions
trivial requests. Submodularity shows that adjoining the walk to
$L,R$ increases rank by at most $z$. Hence $g(L,R)\ge2-z$ and
\[
 g(S)\le g(S,L)+g(S,R)-g(L,R)
 \le (1+x-\delta)+(1+y-\delta)-(2-z)\le1+r-\delta .
\]

For the extension, enlarge the span on $S$ to a space of dimension
$1+r$ and split it as $Z\oplus X\oplus Y$ of dimensions $z,x,y$.
Take additional independent summands $E_L,E_R$ of dimensions
$1-z-y,1-z-x$. Both are nonnegative by the bounds on $r$.
Set
\[
       L=Z+Y+E_L,\qquad R=Z+X+E_R.
\]
The span with $S$ has dimension $1+x$ for $L$ and $1+y$ for $R$.
The two units together span $2-z$ dimensions. At each step of the
walk exchange a different $w$-dimensional part of $Z$ for unused
dimensions outside $L+R$. This uses at most two units in all and
ends disjoint from $R$. Each subsidiary cap extends independently.
\end{proof}

\begin{lemma}\label{lem:generate}
A cap of size $e$ can be built effectively.
\end{lemma}
\begin{proof}
Use integer numerators with denominator $b$. Close $\{a\}$ under
Lemma~\ref{lem:cap}. Let $c$ be the smallest positive numerator in the
closure. For $x=a$ or $x=c$ take the largest $m$ with $x+mc\le b$.
Use arms $x,c$ and $m$ steps of size $c$ in numerator units. Then
$x+(m+1)c-b$ is positive and at most $c$, so it is permitted and
equals $c$ by minimality. Thus $c$ divides both $b-c$ and $b-a$,
giving $c=1$. All the required searches are finite,
since the numerators never increase and only positive step sizes
are needed.
\end{proof}

For example, with $a/b=3/8$, use two arms of size $3/8$ and one
step of size $3/8$ to obtain $1/8$. An explicit descending algorithm
takes a current numerator $c>1$. If $c$ does not divide $b$, take
the two arms and every step equal to $c$ until the sum first exceeds
$b$. Otherwise start with $a$ and add copies of $c$ until that happens,
using $a,c$ as arms. In either case the positive excess is strictly
below $c$, since in the second case $c$ cannot divide $a$.

\subsection{Two anchors}

\begin{proposition}\label{prop:frac}
From a nonempty instance $G$ one can construct a single-unicast graph
$H$ with an acyclic pair and
\[
 q\le\PM(H)\le B(H)\le q+e(B(G)-k)_+,\qquad
 B(H)=q\ \Longleftrightarrow\ B(G)\le k.
\]
\end{proposition}
\begin{proof}
Prepare $G$ at $k$ as in Lemma~\ref{lem:convert}. It now has just
one receiver per message. Use anchors $T=\{U,V\}$. Walk two steps of
cap $e$ from $U$ to a new endpoint and have $V$ demand its own
message with that endpoint missing. As in
Lemma~\ref{lem:cap} this forces $g(T)\ge2-2e$ and supplies an
acyclic pair.

For each old $i$ introduce $A_i,B_i,A'_i,C_i$ with $A_i,C_i$
independent by the request $(C_i;\{A_i\})$.
Use the following path twice, for the endpoint pairs
$(X,D)=(A_i,B_i)$ and $(A'_i,C_i)$. Take $b-1$ steps from $X$ to $D$,
with fresh internal vertices and a cap $e$ on each consecutive pair.
Add $U$ to the first capped list and $V$ to the last. For $b=2$ both
go on the same list. Give $B_i$ its one old simulation request.
Each remaining message without a request receives a trivial one.
The caps add no requests on existing messages, so the resulting
graph is already single unicast.

Write the total rank as $q-\delta$ with $\delta\ge0$.
Successive lists share a unit, giving
\begin{equation}\label{eq:path}
      g(T,X,D)\le1+(b-1)(e-\delta)=2-e-(b-1)\delta .
\end{equation}
Together the two paths force
\[
 2\le g(T,A_i,C_i)
 \le g(T,A_i)+g(T,C_i)-g(T)\le 2-2(b-1)\delta .
\]
Since there is at least one old message and $b\ge2$, this forces
$\delta=0$ and proves $\PM(H)\ge q$. All inequalities are equalities.
Hence $g(T)=2-2e$ and both $A_i$ and $C_i$ add $e$ to $T$. By
\eqref{eq:path}, $B_i$ adds nothing to $T,A_i$. This gives
\eqref{eq:common}, so Lemma~\ref{lem:extract} proves the converse.

\lead{Realization of the walks.}
In \eqref{eq:lift} split $P,Q$ into $b-1$ blocks $p_j,q_j$ respectively,
each of dimension $e$. Put
\[
 U=P+q_1,\quad V=Q+p_{b-1},\qquad
 A_i=P+x_i,\quad B_i=Q+x_i,\quad A'_i=P+c_i,\quad C_i=Q+c_i,
\]
where $c_i$ is another coordinate of the frame through $i$.
For the walk from $U$ replace $q_1$ and $p_{b-1}$ in turn by two
distinct blocks of a chosen frame. Its endpoint misses $V$ entirely.
For either of the two paths keep a block $x$ fixed, with $x=x_i$ or
$c_i$. At step $j$ use the space
\[
       x+\sum_{h=1}^{j}q_h+\sum_{h=j+1}^{b-1}p_h
        \qquad (0\le j\le b-1).
\]
The two successive spaces span $1+e$ units. At the first exchange
this span contains $U$, at the last it contains $V$. Both inclusions
hold when $b=2$. Thus all cap extensions fit, and $A_i,C_i$ are
disjoint. All local requests
are confined to one frame with the exterior spaces. The input cost after
preparation is at most $\max(k,B(G))$. Taking limits proves the bound
for all objectives.
\end{proof}

\section{Imposing symmetric side information}\label{sec:sym}

A directed request can interact with many other requests, both as a
demand and as interference. Simply reversing all its missing arcs
may increase the cost. We use two steps. First we express each
directed request by a small undirected graph. Then we split its
vertices to limit the degree.

\begin{proposition}\label{prop:sym}
From any nonempty directed graph $D$ with $n$ vertices and $d$
ordered missing pairs one can construct an undirected graph $R$
on $200n+8d$ vertices, with maximum missing degree four and a
missing triangle. It satisfies
\begin{align*}
  \beta(R)\le3 &\ \Longrightarrow\ \beta(D)\le3,\\
  B(R)\le3 &\ \Longleftrightarrow\ B(D)\le3
       \qquad (B=\beta_F,\lin).
\end{align*}
A linear code on $D$ of width $s$ and length $3s+h$, $h\ge0$, gives
one on $R$ over the same field with width $ms$ and length
$m(3s+3h)$ for some positive integer $m$.
\end{proposition}

\subsection{One pair of tests per request}

Retain the old messages as principal vertices, without edges among
them in the new missing graph. For each request $(B;J)$ add eleven
private vertices $U,V,C$ and $X_j,O_j,Y_j,Z_j$ for $j=1,2$. Use
exactly these undirected missing edges.
\begin{itemize}
\item Join $U$ to all vertices of $J$ and to $C,O_1,O_2$.
Join $V$ to $B,C,X_1,X_2$, and join $B$ to $C$.
\item For $j=1,2$ make $X_j,O_j,Z_j$ a triangle and join $Z_j$ to $Y_j$.
Make $Y_1,Y_2,C$ a triangle.
\end{itemize}
There are $12n$ vertices and $19n+d$ edges. Let $g$ be feasible
at total at most three. Every neighborhood has rank at most two,
since its receiver adds a unit. Every adjacent pair has rank two
and every triangle has rank three. Set $P=J\cup\{C,O_1,O_2\}$.
It has rank at most two by the test at $U$. In the neighborhood of
$V$, the pair $B,C$ spans $X_1,X_2$. Similarly $X_j,O_j$ span
$Y_j$ by the test at $Z_j$. Thus $P,B$ spans the triangle
$Y_1,Y_2,C$, so $g(B\mid P)=1$. This implies $g(B\mid J)=1$.
Apply Lemma~\ref{lem:extract} with the principal vertices, no
anchors, $e=1$ and $k=u=3$. This proves all reverse implications
for this step.

\subsection{Realizing every missing edge in both directions}

Use column and row spaces as in Section~\ref{sec:extract}. Each row
space must pair nonsingularly with its own column space and kill every
neighbor's column space. No symmetric form is required.

\lead{Accommodating excess.}
Normalize the decoder of each old message to have identity diagonal
product. Write $s'=s+h$. Add two common $h$-blocks to the ambient
space of dimension $3s+h$. For each request separately, let $B^+$
denote its old column space enlarged by the first new block, and
$P$ its decoder kernel enlarged by the second. These are complementary
of dimensions $s',2s'$ in dimension $3s'$. Every \emph{original}
interfering column lies in $P$. We do not need its enlargement to do so.

\lead{One assignment of principal rows.}
Work temporarily over an algebraic closure. Choose a single linear
isomorphism $\phi$ from the ambient space to its dual. For a column
space $L$ write $L^*=\phi(L)$. We specify generic conditions on
$\phi$ for each request. Require $P^*,P$ to pair perfectly. Then
$D_0=\operatorname{ann}(P^*)$ complements $P$. Projection along $P$
identifies $B^+$ with $D_0$. Let $A$ be the image of $B^+$ under
the other projection, onto $P$ along $D_0$. Require $\dim A=s'$ and
require $(B^+)^*$ to pair nonsingularly with each of $A,D_0,B^+$.
Set $C_0=P\cap\operatorname{ann}((B^+)^*)$. Thus $P=A\oplus C_0$.

These are nonvanishing conditions on minors, after clearing
denominators in the projections. For each request alone choose
coordinates with $P$ the first two blocks and $B^+$ the columns
$(I,0,I)$ stacked vertically. Prescribe $P^*$ to be the first two
row blocks and $(B^+)^*$ the row $(I,0,\lambda I)$ for
$\lambda\ne0,-1$. Both decompositions are direct, so this prescription
extends to an isomorphism and satisfies all the conditions for that
request. Also require each original principal column space to pair
perfectly with its image. Each such condition is separately possible
by extending a basis. A finite product of the resulting nonzero
polynomials is nonzero and has a nonzero value over the infinite field.
This gives a simultaneous choice.

\lead{Private rows and columns.}
Use $A,C_0,D_0$ as coordinates, with bases on $A,D_0$ inherited
from the same basis of $B^+$ by projection. The first block of
$(B^+)^*$ can be normalized to $I$. Thus the first line of the
following table holds with $K$ and $I+K$ invertible. Entries in the
middle column are stacked vertically. Write $1$ for the identity.
\[
\begin{array}{c@{\qquad}c@{\qquad}c}
\toprule
\text{vertex}&\text{column}&\text{row}\\
\midrule
 B^+ &(1,0,1)&(1,0,K)\\
 C &(0,1,0)&(0,1,0)\\
 U &(0,0,1)&(0,0,1)\\
 V &(K,0,-1)&(1,0,-1)\\
 X_j &(1,1,1)&(1,R-1,K)\\
 O_j &(R-1,-1,0)&(R-1,1-R,0)\\
 Y_j &(R,0,1)&(R,0,K)\\
 Z_j &(K,K,-R)&(1,R-1,-R)\\
 \bottomrule
\end{array}
\]
For the last four lines put $R=R_j$, where $R_1=tI$ and
$R_2=-t^{-1}K$. The two matrices commute with $K$ and their product
in either order is $-K$, which gives both zeros on $Y_1Y_2$.
The other private edges and the edges to $B^+$ give zero by direct
multiplication. Across an edge from $U$ to $J$, its row kills $P$
and its column is killed by $P^*$, which contains the rows assigned
to the original interferers. The last four diagonal products are
\[
       R+K,\qquad R(R-1),\qquad R^2+K,\qquad R(R+K).
\]
It suffices to avoid $t=0,1$ and roots of the two monic polynomials
$\det(tI+K)$ and $\det(t^2I+K)$. For the second arm use
$R_2-1=-t^{-1}(K+tI)$, $R_2+K=(1-t^{-1})K$ and
$R_2^2+K=t^{-2}K(K+t^2I)$. These identities include characteristic two.
For example, take $K=\left(\begin{smallmatrix}2&1\\0&2\end{smallmatrix}\right)$
over $\mathbb F_5$. At $t=2$ the two determinants are both $1$,
whereas $t=1$ makes the $O_1$ product singular.

Keep only each original principal space and its assigned image.
Restrict every private pair to $s$ dual basis vectors on each side.
All edge zeros survive. The length is $3s+3h$. Finitely many
coefficients in the algebraic closure lie in a common finite
extension, so restriction of scalars gives the stated multiplier
$m$. The graph itself used no field choices.

\subsection{Splitting the incidences}

For a vertex of missing degree $d_i$ use a cycle of $d_i+1$
positions, one per incident edge and one spare. At position $k$
make four vertices $M_k,L_k,P_k,Q_k$. Join $P_k,Q_k$ to each other
and to each of $M_k,M_{k+1},L_k$ with cyclic indices. For a
one-position cycle the two $M$'s coincide and duplicate edges are
ignored. Replace each old edge by the edge between the two assigned
$L$'s. There are no other missing edges. The degrees at $M,L,P,Q$
are at most $4,3,4,4$ respectively. The count is
$4(12n+2(19n+d))=200n+8d$.

For a linear fit of length at least three widths, give $M_k,L_k$
the old vertex's pair. Complete its columns by a basis of the
normalized decoder kernel. Use two disjoint blocks of one width
from this basis for $P_k,Q_k$ and the corresponding rows of the
dual basis for their decoders. This costs no extra length or width.

Conversely at total at most three the triple $M_k,M_{k+1},L_k$
has rank one since $P_k,Q_k$ add two units in succession. Its
members may replace one another in any union. Their \emph{whole
neighborhoods} may also replace one another. Indeed each neighborhood
has rank at most two and contains the rank-two pair $P_k,Q_k$.
Both replacement rules propagate around the cycle. Choose one $M$
as representative of each old vertex. For an old edge $ij$, the
representative of $j$ lies in the closure of the neighborhood of the
representative of $i$, by the edge between the two leaves and the
two replacement rules. All old interfering representatives therefore
lie jointly in this closure. The unit increment at the representative
of $i$ descends to the old request. Apply Lemma~\ref{lem:extract}
again with $e=1$, $k=u=3$ and no anchors. Every position contains
a triangle. This finishes Proposition~\ref{prop:sym}, since one may
pad to length $3s$ before the first step and then take limits, even
with varying fields.

\subsection{Symmetric fractional tests}\label{sec:symfrac}

Suppose $G$ has symmetric missing edges and every vertex belongs to
a missing $k$-clique, where $k=a+2$. This is exactly what we have
after adding $a-1$ isolates to $R$, since every vertex of $R$ is
in a missing triangle. Use these cliques as the frames in
Proposition~\ref{prop:frac}, omitting the preparation by $D_k$.
Replace every missing arc of the result by a missing undirected edge.
All the directed unit increments follow by diminishing increments, so
the reverse implications and the polymatroid lower bound still hold.

The forward estimate for \emph{linear} rates also holds. Take the
old column and normalized row blocks of width $s$ in length $\ell$.
Extend the ambient space by the $2(b-1)$ exterior blocks of width
$s$, with their dual rows. Every message of the fractional graph
can be assigned a set of $b$ blocks exactly as in the walks of
Section~\ref{sec:frac}. Within a cap of size $r$, enlarge the tested
union of blocks to $b+br$ blocks, using the available $2b+a$ in its
frame and exterior spaces. Since every generated $r$ is at most
$a/b$, we have $b+br\le b+a$, leaving at least $b$ blocks.
The decomposition and exchanges of
Lemma~\ref{lem:cap} use whole blocks throughout. In the initial cap
the fresh demand takes $b$ unused blocks.

Concatenate columns and stack rows in the same order within each
position. Distinct blocks in one frame have zero products in both
directions, since the frame is a missing clique. Thus the diagonal
products are identity and all local edge products are zero in both
directions. The exterior blocks are common across frames. On each
simulation edge $B_i A_j$ the exterior parts $Q,P$ are disjoint,
and the two old block products vanish by symmetry of $G$. This
gives width $bs$ and length $\ell+2(b-1)s$.

There is also a direct way to check the only property of a frame used
in this linear argument. If every valid encoder determines coordinate
$i$ when only a set $S$ of inputs can vary, with $i\in S$, then each
other $j\in S$ must be missing in at least one direction relative to
$i$. Otherwise broadcast their sum and send every other symbol
individually. This valid encoder does not determine $i$ from outside
$S$. On a symmetric input graph this test forces both missing directions.

\section{Hard instances at six}\label{sec:source}

The external input is one theorem on groups. A group $\Gamma$ is
\emph{sofic} if for each finite $A\subset\Gamma$ and $\eps>0$ there are
$n\ge1$ and permutations $\theta(a)$ of $n$ points for $a\in A$ such
that, in the normalized Hamming distance, $\theta(a)\theta(b)$ is within
$\eps$ of $\theta(ab)$ when $a,b,ab\in A$, $\theta(1)$ is within $\eps$ of
the identity, and distinct elements have images at distance at least
$1-\eps$. K\"uhne and Yashfe \cite[Theorem~2.11]{KY} prove that some
finitely presented, torsion-free sofic group has an undecidable word
problem. Fix a presentation of such a group $\Gamma$.

\begin{proposition}[Source at six]\label{prop:source}
From each word $w$ in the generators of\/ $\Gamma$ one can compute a
groupcast instance $G_w$ with the following properties. If $w\ne1$ in
$\Gamma$ then $\beta_F(G_w)=6$ for every field $F$. If $w=1$ in
$\Gamma$ then $\beta(G_w)>6$.
\end{proposition}

The instance is a variant of the one in \cite[Section~5.7]{AN}, with the
same linear codes. The proof of the second assertion follows
\cite[Section~5.8]{AN} until its last step, including the use of common
observations. We write out all steps since that manuscript is not
refereed. In this section it is easier to list what a receiver knows.
We write $K\vdash i$ for a receiver that demands $i$ and knows exactly
the messages in $K$.

\subsection{The instance}

\lead{Table.}
Let $\Lambda$ be a finite set of labels with a unit $e$ and a finite list
of formal products $xy=z$ on $\Lambda$. We require that $ex=x$
and $xe=x$ are listed, and that each $x$ has some $y$ with $xy=e$ and
$yx=e$ listed. An \emph{action} of the table assigns permutations of a
set to the labels, with the identity at $e$, that satisfy every listed
product.

Take labels for a fixed finite part of $\Gamma$ that is closed under
inverses and contains $1$, the letters and their inverses, and all prefixes of the
relators. List all products that hold among them. For
$w=a_1\cdots a_r$ add new labels $p_0,\ldots,p_r$ and formal inverses
$p_j'$. List $p_0e=e$, $p_{j-1}a_j=p_j$, both products of $p_j$ with
$p_j'$, and all products with the unit. The marked label is $p_r$. In each
action the labels of the fixed part satisfy the relators, by following their
prefixes, so they define a homomorphism from $\Gamma$, and $p_r$ acts as
the image of $w$. Hence
\begin{equation}\label{eq:trivial}
 w=1\text{ in }\Gamma\ \Longrightarrow\
 p_r\text{ acts trivially in every action of the table.}
\end{equation}
Evaluation in $\Gamma$ respects all listed products. The fixed part does
not depend on $w$, so the table is a computable function of $w$.

\lead{Messages and requests.}
There is one port $x_{ij}$ for each label $x$ and each ordered pair of
distinct nodes $i,j\in\{1,2,3,4\}$. Let $\ell=|\Lambda|$ and let $m$ be
the number of ports. The messages are $D_{ix}$ for every node $i$ and
label $x$, one mask $L_s$ for each port $s$, four outputs
$Y_1,\ldots,Y_4$ and two checks $W,Z$. Write $D_i=(D_{ix})_x$ and
let $D$ and $L$ be the lists of all $D_{ix}$ and of all $L_s$. A minus
subscript removes entries. In a \emph{reversible} list each entry is
demanded by a receiver that knows exactly the others. The requests are
\begin{enumerate}
\setlength{\itemsep}{1pt}
\renewcommand{\labelenumi}{(\roman{enumi})}
\item the reversible lists $(Y_i,D_i,(L_s)_{s\ni i})$ for each node $i$,
and $(W,D)$ and $(Z,D)$,
\item $W,D_{-i},L\vdash Y_i$ for each node $i$,
\item $Y_j,L_{-s},Z,D\setminus\{D_{ie},D_{jx}\}\vdash Y_i$ for each port
$s=x_{ij}$,
\item $Y_2,Y_3,Y_4,D,L_{-S}\vdash Y_1$ for each square $S$ below, and
$Y_1,Y_3,D,L_{-M}\vdash L_{w_{13}}$ for $M=\{e_{13},w_{13}\}$, where
$w_{13}$ is the port of the marked label.
\end{enumerate}
A square is given by a listed product $xy=z$ and an ordering $(i,k,j)$ of
$\{1,2,3\}$. Its ports are $x_{i4},y_{4k},z_{ij},e_{jk}$, forming a cycle
through all four nodes. When $y=e$ we use $e_{k4}$ in place of
$e_{4k}$. Each of $W,Z,Y_1,\ldots,Y_4$ is demanded by a receiver missing
the other five, so $\MA(G_w)\ge6$.

\subsection{Linear codes when the word is nontrivial}

Take vectors of length $n$ over $F$ for the $D_{ix}$ and $L_s$. Let $P_x$ be
invertible matrices with $P_e=I$, put $U_i=\sum_xD_{ix}$ and set
\[
 W=\sum_iU_i,\qquad Z=\sum_{i,x}P_xD_{ix},\qquad
 Y_i=U_i+\sum_{s=x_{ij}}L_s-\sum_{s=x_{ji}}P_x^{-1}L_s .
\]
All requests in (i) and (ii) can be decoded. In (iii) the mask cancels
from $Y_i+P_xY_j$, and the unknown data contribute
$D_{ie}+P_xD_{jx}$, which $Z$ supplies. For a square subtract all known
terms from the outputs and combine them with weights $I,P_x,P_xP_y,P_z$
at the nodes $i,4,k,j$. All masks cancel except for the term
$(P_z-P_xP_y)L_{e_{jk}}$. The weights are invertible, so $Y_1$ is
determined on the subspace where these terms vanish. In the last
request the known terms leave $(I-P_w^{-1})L_{w_{13}}$, so it is enough to
restrict $L_{w_{13}}$ to a complement of $\ker(I-P_w)$.

Suppose $w\ne1$. Use permutation matrices of a sofic approximation at
the group elements of the labels, with $P_e$ replaced by $I$. As the
approximation improves, $P_z-P_xP_y$ has rank $o(n)$ over every field,
since the two permutations differ at $o(n)$ points. For fixed $d$, the
elements $w,\ldots,w^d$ are not the identity, since $\Gamma$ is
torsion-free. If the approximation includes them, the first $d$ powers
of the permutation at $w$ have $o(n)$ fixed points. It then has at most
$n/(d+1)+o(n)$ cycles. The kernel of $I-P_w$ has one dimension for each
cycle in every characteristic. Letting $d$ grow, the restrictions cost
$o(n)$ dimensions. We get a linear storage space of dimension at least
$(4\ell+m)n-o(n)$ among the $4\ell+m+6$ messages. The quotient by it is
a valid linear encoder of rate $6+o(1)$. Hence $\beta_F(G_w)=6$ for
every $F$.

\subsection{Common observations}

It remains to treat $w=1$. We use limits of storage sets and add new
coordinates to them. Call $h$ a \emph{profile} on a finite set $I$ of
positions if it is a limit of functions $\log|S_A|/\nu$, where $S$ is a
finite set of words indexed by $I$, $\nu\to\infty$, and
\[
 |S_A|L(A,C)\le r|S_{A\cup C}|\qquad(A,C\subseteq I),\qquad \log r=o(\nu).
\]
Here the alphabets may depend on the position, and $L(A,C)$ is as in
Lemma~\ref{lem:regular}. That lemma gives profiles with $\nu=\log N$. A
profile is increasing and submodular. Write $h(C\mid A)=h(A,C)-h(A)$ and
$I(A;B\mid C)=h(A,C)+h(B,C)-h(A,B,C)-h(C)$. We say that $A$
\emph{determines} $C$ if $h(C\mid A)=0$. If $A$ and $B$ both determine
$C$, and $A,B$ together determine $E$, then submodularity gives
\begin{equation}\label{eq:meet}
 h(E)+h(C)\le h(A)+h(B).
\end{equation}

\begin{lemma}[Common observation]\label{lem:common}
Suppose $I(A;B\mid C)=I(A;C\mid B)=I(B;C\mid A)=0$. Then $h$ extends to a
profile with one more position $v$, determined by each of $A,B,C$, with
$h(v)=I(A;B)$. The values of $h$ on old positions do not change.
\end{lemma}
\begin{proof}
Put $E=B\cup C$. For a value $y\in S_E$ let $n(y)$ be the number of
values $a\in S_A$ that occur together with $y$ in a word of $S$. The words
whose value on $E$ is $y$ split into $n(y)$ classes by their value on $A$,
each of size at most $r|S|/|S_{A\cup E}|$. Hence fewer than half of the
words of $S$ satisfy $n(y)<|S_{A\cup E}|/(2r|S_E|)$. Discard them and put
$\theta=|S_{A\cup E}|/(2r|S_A||S_E|)$. Every remaining word is compatible
with at least $\theta|S_A|$ values on $A$. Choose values
$a_1,a_2,\ldots$ in $S_A$ one at a time, each compatible with at least a
fraction $\theta$ of the words that are compatible with none of the
previous ones. After $\lceil1/\theta\rceil$ steps at least half of the
words are compatible with some $a_t$. Keep these and let $v$ be the first
compatible $a_t$. It is a function of the value on $E$ and takes at most
$2/\theta$ values.

Pass to a regular subset for the extended words by the coloring in the
proof of Lemma~\ref{lem:regular}, with base two. This loses a factor
polynomial in $\log|S|$. A fiber of $S$ over a value on $X$ has at
most $r|S|/|S_X|$ words, so each old projection shrinks by at most a factor
$e^{o(\nu)}$. Take a limit. Then $h(v)\le I(A;E)$. If
$v=a$, the value on any $X\subseteq E$ is compatible with $a$, so
$h(X\mid v)\le h(X\mid A)$. With $X=E$ this gives $h(v)\ge I(A;E)$. With
$X=B$ it gives
\[
 h(v\mid B)\le I(A;E)+h(B\mid A)-h(B)=I(A;C\mid B)=0 .
\]
The same holds for $C$. Thus $A\cup B$ and $A\cup C$ determine $v$, and
by submodularity $h(v\mid A)\le I(B;C\mid A)=0$. Finally
$I(A;E)=I(A;B)+I(A;C\mid B)=I(A;B)$.
\end{proof}

We can add common observations one after another, for all triples of
finite sets that satisfy the hypothesis, including sets with new
observations. This gives a countable set of observations with a
function $h$ on its finite subsets, in which Lemma~\ref{lem:common} needs no
further extension. We work inside this set. A \emph{unit} is an
observation $v$ with $h(v)=1$. Two units are \emph{equivalent} if they
determine each other.

\subsection{What a rate of six forces}

Suppose $\beta(G_w)\le6$ and take the profile $h$ of Lemma~\ref{lem:regular}. Each
request holds as a determination, single messages have $h\le1$ and
$h$ of all messages is at least $4\ell+m$. Since $D,L$ determine every
message, the $4\ell+m$ messages in $D,L$ are independent units.

\lead{One unit per node.}
Apply Lemma~\ref{lem:common} to $A=D_i$, $B=(Y_i,L)$ and
$C=(W,D_{-i})$. By the reversible lists,
\begin{gather*}
 h(A)=\ell,\qquad h(B)=m+1,\qquad h(C)=3\ell+1,\\
 h(A,B)=\ell+m,\qquad h(A,C)=4\ell,\qquad h(A,B,C)=4\ell+m .
\end{gather*}
For instance $B$ becomes the independent set $D_i,L$ on adding all but
one entry of $D_i$. Request (ii) gives $h(B,C)\le 3\ell+1+m$. The three
conditional terms are therefore at most zero, and $I(A;B)=1$. We obtain a
unit $U_i$ determined by $D_i$, by $(Y_i,L)$ and by $(W,D_{-i})$. The
$U_i$ are independent of each other and of $L$, since the lists $D_i$ and $L$ are.
Given $L$, the units $Y_i$ and $U_i$ determine each other. Consequently
$U_i$ and $D_i$ with any one entry deleted determine $D_i$. With $L$ given
this is the reversible list at $i$, and $L$ is independent of $D$.

\lead{One unit per port.}
For $s=x_{ij}$ take $A=(U_i,U_j)$, $B=(Y_i,Y_j,L_{-s})$ and
$C=(Z,D\setminus\{D_{ie},D_{jx}\})$. Then
\begin{gather*}
 h(A)=2,\qquad h(B)=m+1,\qquad h(C)=4\ell-1,\\
 h(A,B)=m+2,\qquad h(A,C)=4\ell,\qquad h(A,B,C)=4\ell+m .
\end{gather*}
Indeed adding $L_s$ to $B$ gives $m+2$, and the outputs have $h\le1$. Also $D,B$
determine $L_s$, so $h(B\mid A)\ge m$. Request (iii) gives $h(B,C)\le h(C)+m$.
Again all three conditional terms vanish and $I(A;B)=1$. We obtain a unit
$T_s$ determined by $(U_i,U_j)$ and by $(Y_i,Y_j,L_{-s})$. It is
independent of $U_i$. To see this, $D$ and $(Y_i,L_{-s})$ determine $L_s$, so
$(U_i,Y_i,L_{-s})$ has $h=m+1$ and determines $L$. Adding $Y_j$ gives
$m+2$ since $U_j$ is independent of $U_i,L$. Thus $U_i$ is independent of $B$. The same
holds for $U_j$.

In general call a unit $p$ an \emph{edge} on $ij$ if it is determined by
$U_i,U_j$ and independent of each of them. Then any two of $U_i,U_j,p$
determine the third. So $T_s$ is an edge on $ij$. Moreover $T_s$ is
determined by $Y_i,Y_j$ and those $L_t$, $t\ne s$, whose port touches $i$ or
$j$. Indeed the other masks are independent of $D$ and the masks that
touch $i$ or $j$, which determine everything else involved.

\lead{Squares.}
Let $S=\{x,y,z,u\}$ be the four ports of a square, with $\{x,u\}$ and
$\{y,z\}$ its pairs of opposite ports. We claim $h(T_S)\le3$, where
$T_S=(T_s)_{s\in S}$. Put $Y=(Y_1,\ldots,Y_4)$ and $B_S=(Y,L_{-S})$. Then
$h(Y,L)=4+m$, so $h(B_S)\ge m$. By (iv), $h(D,B_S)\le4\ell+m-1$. Equality
holds, since on adding one mask of $S$ we recover the others around the
cycle. For an opposite pair $Q$, the list $(Y,L_{-Q})$ has $h\le m+2$. It
determines $T_Q$ by the remark on masks, and with $D$ it determines $L$. By
\eqref{eq:meet} for the lists $(D,B_S)$ and $(Y,L_{-Q})$,
\[
 h(T_Q,B_S)+4\ell+m\le (4\ell+m-1)+(m+2).
\]
Thus $h(T_Q,B_S)\le m+1$ for both pairs, and submodularity gives
$h(T_S,B_S)\le m+2$. Using \eqref{eq:meet} for $D$ and $(T_S,B_S)$ we get
$h(T_S)\le 4\ell+(m+2)-(4\ell+m-1)=3$.

\lead{The mark.}
Let $M=\{e_{13},w_{13}\}$ and $B=(Y_1,Y_3,L_{-M})$, so $h(B)\le m$. By
(iv) and the list at node 1, $D,B$ determine $L$. Hence $h(B)=m$ and $D$
is independent of $B$. The two missing masks add two units to $B$, so
they are independent given $B$. Each of $T_{e_{13}}$ and $T_{w_{13}}$ is
determined by $B$ and the mask of the other port. They are therefore
independent given $B$. Since both are determined by $D$, each
remains a unit given $B$. Hence
\begin{equation}\label{eq:mark}
 h(T_{e_{13}},T_{w_{13}})=2 .
\end{equation}

\subsection{Labels as permutations}

Edges $p$ on $ij$, $q$ on $jk$ and $r$ on $ik$, for distinct $i,j,k$,
form a \emph{face} if $h(p,q,r)=2$. Two edges on different sides of a
triangle have $h=2$, since $U_j$ can be added to recover $U_i,U_k$. So any
two edges of a face determine the third. We need four facts.
Here $i,j,k,l$ are the four nodes in any order.
\begin{enumerate}
\setlength{\itemsep}{1pt}
\renewcommand{\labelenumi}{(\alph{enumi})}
\item Two edges of a face determine the third edge up to equivalence.
\item Suppose the triangles $ijl,jkl,ikl$ have faces that agree on the
edges at $l$. Then their edges on $ij,jk,ik$ form a face.
\item Let $p,q$ be edges on $ij,jk$ and $p',q'$ on $il,lk$ with
$h(p,q,p',q')\le3$. Then there is an edge on $ik$ that forms a face with
$p,q$ and a face with $p',q'$.
\item If in (c) an edge $v$ on $ik$ forms a face with $p,q$, then it
also does with $p',q'$.
\end{enumerate}
For (a) let $r,r'$ be two choices on $ik$. Apply \eqref{eq:meet} to
$(U_i,U_k)$ and $(p,q)$, which together determine $U_i,U_j,U_k$. This gives
$h(r,r')\le2+2-3$. For (b) use $(U_i,U_j,U_k)$ and the three edges
at $l$, both with $h\le3$, which together determine all four $U$'s. The
three edges have $h\le3+3-4$. For (c) apply Lemma~\ref{lem:common} to
$(U_i,U_k),(p,q),(p',q')$. Each has $h=2$, two together have $h\le3$ and
all three have $h=4$. The common unit $v$ is independent of $U_i$, by
\eqref{eq:meet} for $(U_i,v)$ and $(p,q)$, which together determine
$U_i,U_j,U_k$. The same holds for $U_k$. For (d) compare $(U_i,U_l,U_k)$ and
$(p,q,p',q')$ as in (b).

\lead{Edges for labels.}
Write $T^x_{ij}$ for $T_{x_{ij}}$, and let $c_i=T^e_{i4}$. As in the squares,
$T^e_{4k}$ below stands for $c_k$. For a label $z$ and
$\{i,j,k\}=\{1,2,3\}$, the square of $ze=z$ and (c) give an edge
$V^z_{ik}$ that forms faces with $T^z_{ij},T^e_{jk}$ and with
$T^z_{i4},c_k$. By (d) and the square of $xy=z$, it also forms a face with
$T^x_{i4},T^y_{4k}$ whenever $xy=z$ is listed. Apply this to $xe=x$ on
$ij$, to $ey=y$ on $jk$ and to $xy=z$ on $ik$. The three faces have the
edges $T^x_{i4},c_j,T^y_{4k}$ at the node $4$. By (b),
\begin{equation}\label{eq:label}
 V^x_{ij},\ V^y_{jk},\ V^z_{ik}\quad\text{form a face for each listed }
 xy=z .
\end{equation}

\lead{Columns.}
A \emph{column} is a triple $p=(p_1,p_2,p_3)$ of edges $p_i$ on $i4$
such that $V^e_{ij},p_j,p_i$ form a face for all distinct $i,j\le3$. The
triple $c$ is a column. For a label $x$ and a column $p$ we claim that
there is a column $q$ such that $V^x_{ij},p_j,q_i$ form a face for all
distinct $i,j\le3$. Fix $i$ and let $j,k$ be the other two. The four
edges $V^x_{ij},p_j,V^x_{ik},p_k$ have $h\le3$. Indeed $p_j,p_k$ determine
$V^e_{jk}$, and with $V^x_{ij}$ this determines $V^x_{ik}$ by
\eqref{eq:label} for $xe=x$. Now (c) gives $q_i$. That $q$ is a column
follows from (b) at the node $k$, using \eqref{eq:label} for $ex=x$.
By (a) the column $q$ is unique up to equivalence in each entry, and
replacing $p$ by an equivalent column does not change it. Write $q=x\cdot p$.

If $xy=z$ is listed then $x\cdot(y\cdot p)=z\cdot p$. This is (b) at the node
$j$ for the face \eqref{eq:label} and the faces that define $q=y\cdot p$ and
$x\cdot q$. By definition $e\cdot p=p$. Labels have inverses in the
table, so they permute the set of equivalence classes of columns, and this is an
action of the table.

\begin{proof}[End of the proof of Proposition~\ref{prop:source}]
Suppose $w=1$ in $\Gamma$ and $\beta(G_w)\le6$. Write $w$ also for the marked label. By
\eqref{eq:trivial} it fixes the column $c$. So $V^w_{12},c_2,c_1$ and
$V^e_{12},c_2,c_1$ are faces, and $V^w_{12},V^e_{12}$ are equivalent by
(a). The units $T^e_{13}$ and $T^w_{13}$ form faces with $T^e_{32}$ and
$V^e_{12}$, respectively $V^w_{12}$. Therefore
$h(T^e_{13},T^w_{13},T^e_{32})\le2$. By \eqref{eq:mark} the first two are
independent, so they determine $U_1,U_3$. With $T^e_{32}$ they determine
$U_2$ as well, and $h\ge3$. This contradiction proves
$\beta(G_w)>6$.
\end{proof}

\section{Comparison and computability}\label{sec:finish}

\subsection{Moving a threshold}

\begin{proof}[Proof of Theorem~\ref{th:transfer}]
In a disjoint union with no side information across components,
rates add for $\beta$ and for each fixed $\beta_F$. Indeed a storage
set projects to storage sets for both components, so its size is at most
the product of their two maxima. Apply \eqref{eq:storage}. In the
linear case project the kernel of a code. The image in each component
is a linear storage set, hence is the kernel of a valid linear encoder
there by taking the quotient. This gives the lower bound by dimension.
For the reverse bounds concatenate codes at a common width, using
repetition. For $\lin$ we use additivity only for identical copies or
addition of isolates, when taking the infimum commutes with the formula.
An isolate is a new message with no side information in either direction.
It adds one also to $\MA$ and $\PM$, by the increment with all other
messages missing and the direct sum construction.

Write $r=m/b$. Take $b$ copies of $G$ and add three isolates
to reach threshold $m+3$. When the integer threshold $k$ exceeds
three, add one isolate if $k$ is odd and use Proposition~\ref{prop:int}
to reach $1+\lceil k/2\rceil<k$. Each step at least halves any
positive excess. At three we can repeat the contraction without
changing the threshold by adding one isolate and applying the
$4\to3$ step. Do this at least once. Since sending every message
gives an effective upper bound independent of the field, the field
excess can be made smaller than any specified $\eta>0$.
Denote the resulting directed graph by $D$.

For $H$ proceed from $D$. For $S$ first apply Proposition~\ref{prop:sym}
to $D$. This increases the field excess bound to $3\eta$, gives a
missing triangle and preserves all needed directions of comparison.
For either output an integer target $q$ now needs just $q-3$
isolates. Otherwise write $q=2+a/b'+j$ with $0<a<b'$,
$(a,b')=1$ and integer $j\ge0$. Add $a-1$ isolates, apply
Proposition~\ref{prop:frac} for $H$ or its symmetric version in
Section~\ref{sec:symfrac} for $S$, and add $j$ isolates.
The directed construction preserves equivalence for all objectives,
while the symmetric construction preserves equivalence for linear
objectives and gives the unrestricted converse. The linear estimates
are uniform in the field, hence also hold on taking infima.

For clarity, take a source bound $m/b+\rho$ over one field, with
$\rho\ge0$. After taking copies the excess is at most $b\rho$.
The first integer reductions do not increase it. Each extra
contraction at three divides it by two. Thus with $c$ extra
contractions the field rate of $S$ is at most $q+3b\rho/2^c$,
including when the final fractional step decreases the excess
further. One can always take $\rho=|V(G)|$, uniformly in the field.

Before final padding the last nontrivial construction supplies the
polymatroid lower bound and an acyclic set of the required size. At
three the directed graph has a frame and the symmetric graph has a
missing triangle. At a fractional target the preliminary walk gives
an acyclic pair. Choose $3\eta$ below both the requested tolerance and
$\lfloor q\rfloor+1-q$. Then $\MA$ cannot be any larger. The graphs
use only finite choices and rational arithmetic.
\end{proof}

\subsection{The cutoff}

\begin{proof}[Proof of Theorem~\ref{th:main}]
\emph{The source at six.}
Take the instances $G_w$ of Proposition~\ref{prop:source} and apply
Lemma~\ref{lem:convert} with $k=6$. This gives single-unicast graphs
with $\beta_F\le6$ for every field $F$ if $w\ne1$ and with $\beta>6$ if
$w=1$. Words equal to the identity are c.e.\ and the word problem is
undecidable, so the words $w\ne1$ are not c.e. Hence no c.e.\ set of
directed graphs contains every graph with $\beta_F\le6$ for all $F$ and
excludes every graph with $\beta>6$.

\emph{Transferring the promise.}
For $q>2$ choose a positive rational tolerance below $\eps$.
Apply Theorem~\ref{th:transfer} with $r=6$ to these graphs and take
the desired output. It may have $\PM>q$. Test this by rational linear
programming and on strict excess never accept. This loses no
nonidentity word, since in that case the field upper bounds and
$\PM\ge q$ force equality. All remaining outputs satisfy
\eqref{eq:promise}. An identity word still has $\beta>q$ by the
unrestricted converse. A separator on the promise would therefore
enumerate the nonidentity words. Accepting precisely $B=q$ or
$B\le q$ would give such a separator.

\emph{Small thresholds.}
For $q=2$, join two distinct messages by an undirected edge if they
occur together in an interference set $J$. In a feasible $g$ of
total at most two, each such pair has rank one, since the demand
adds another unit. Rank-one pairs have identical closure, so each
connected component has rank one. A demand cannot have an interferer
in its own component.

Conversely if there is no such conflict, assign each component a
distinct line in a plane over a sufficiently large finite field.
All the interferers of a receiver with nonempty $J$ lie in one
component, on a line different from the demand's. Summing one vector
per message gives a valid two-symbol code. This is a finite graph test.
Over a specified field one may work over a finite extension and expand
the symbols in a basis. Finally the empty graph has rate zero, a
nonempty complete side-information graph has rate one by summation,
and every other nonempty graph has a missing arc and an acyclic pair.
These cases decide all $q<2$ as well. In the undirected case the
test at two is just bipartiteness of the missing graph. A bipartition
gives the two sums, and an odd cycle puts adjacent vertices in one
alignment component via a walk of even length.

\emph{The sharp degree at three.}
For an undirected missing graph of maximum degree at most three,
a four-clique forces rate at least four. Otherwise the missing graph
is three-colorable by applying Brooks' theorem componentwise \cite{Brooks}, treating paths
and cycles directly. Sending one sum per color gives rate at most
three. A triangle gives equality. If there is no triangle, the
fractional chromatic number is at most $14/5$ by \cite{DSV}.
Clear denominators of a rational fractional coloring. Each vertex
can then take $t$ colors out of at most $14t/5$, with neighbors
receiving disjoint sets. Send one sum per color, assigning the
$t$ coordinates of each message to its $t$ colors. This gives
rate strictly below three for every objective.
\end{proof}

\subsection{A graph with linear rate 16 over every field}\label{sec:gap}

\begin{proposition}\label{prop:gap}
There is an explicit undirected graph $J$ on 126 vertices with
$\beta(J)\le14$ and $\beta_F(J)=16$ for every field $F$.
\end{proposition}

Lubetzky and Stav \cite{LS} showed that linear codes can be much longer
than nonlinear ones. A graph, its complement and the product bound
below are used in \cite[Appendix~A.3]{AN} to compute a linear rate
exactly. We use the same method for a pair of graphs in which each
field favors one of the two.

\begin{proof}
Let $\omega$ be a nondegenerate alternating form on $\mathbb F_2^6$. The
63 nonzero vectors are the vertices of two graphs. In the missing graph
of $A$ join $v\ne w$ if $\omega(v,w)=0$. In the missing graph of $A'$
join them if $\omega(v,w)=1$. We show that $\beta_F(A)$ and
$\beta_F(A')$ are 9 and 7 in characteristic two, and 7 and 9 in every other
characteristic.

\emph{Length 7.} In characteristic two consider the matrix with entries
$1+\omega(v,w)$. It has ones on the diagonal, zeros at the missing pairs
of $A'$ and rank at most $1+6$. Its rank factorization is a scalar
code, so $\beta_F(A')\le7$. For $A$ identify $\mathbb F_2^6$ with the
subsets of even size of an eight-point set, up to complement, so that
$\omega(S,T)$ is the parity of $|S\cap T|$. Represent a vertex by a set $S$
of size two or four. To $S=\{a,b\}$ assign the vector $e_a-e_b$, and to
a set of size four the vector that is $1$ on $S$ and $-1$ off $S$. The
squared lengths are 2 and 8. The vectors of $v\ne w$ are orthogonal if
$\omega(v,w)=0$. All have sum zero, so they lie in a space of dimension
seven. In characteristic other than two their Gram matrix gives
$\beta_F(A)\le7$.

\emph{Rate 9.} An isotropic subspace of dimension three has seven
nonzero vectors, and no two are joined in the missing graph of $A'$. The
seven pairs that contain a fixed point of the eight are pairwise not
joined in the missing graph of $A$. The symplectic group preserves both
graphs and is transitive on vertices, so the images of either list
cover all vertices equally often. Give each message one symbol for each
image that contains it, and broadcast one sum for each image. The rate is
$63/7$. Thus $\beta_F(A),\beta_F(A')\le9$ for every $F$.

\emph{Product bound.} Each pair of distinct vertices is missing in $A$ or
in $A'$. So the tensor products of the row and column blocks of a
code for $A$ and one for $A'$, with widths $t,t'$ and lengths $l,l'$,
give an identity matrix of size $63tt'$ that factors through dimension
$ll'$. Hence $\beta_F(A)\beta_F(A')\ge63$, and all the bounds above are
equalities.

Let $J$ be the disjoint union of $A$ and $A'$. Rates add, so
$\beta_F(J)=16$. Rational codes for $A$ and binary codes for $A'$
give $\beta(J)\le7+7$.
\end{proof}

\subsection{Fixed optima and strict excess}

\begin{corollary}\label{cor:optimal}
For directed graphs and every rational $q>2$, even given $\beta=q$ and the promise
\eqref{eq:promise}, neither $\beta_F=\beta$ for a prescribed field $F$
nor $\lin=\beta$ is c.e.
\end{corollary}
\begin{proof}
For each word $w$ apply Theorem~\ref{th:transfer} with $r=6$, target 3 and
tolerance one to the graph of $G_w$ from the proof of
Theorem~\ref{th:main}. Let $H_w$ be the directed output and let $K_w$ be the
disjoint union of $H_w$ and the graph $J$ of Proposition~\ref{prop:gap}. For
all $w$ we have $\beta(K_w)\le4+14$. If $w\ne1$ then $\beta_F(H_w)=3$ and
$\beta_F(K_w)=19$ for every $F$, so also $\lin(K_w)=19$. If $w=1$ then
$\beta(H_w)>3$. In that case $\beta_F(K_w)\ge\beta(H_w)+16$ for every $F$, so
$\beta_F(K_w)$ and $\lin(K_w)$ exceed 19. Therefore neither $\beta_F\le19$
nor $\lin\le19$ is c.e.\ on graphs with $\beta\le19$.

Now apply the directed part of Theorem~\ref{th:transfer} with $r=19$ to
the graphs $K_w$, with target $q$ and tolerance below $\eps$. The new
unrestricted optimum is always $q$, forcing $\PM=q$ as well. The
equivalence transfers each test.
\end{proof}

\begin{corollary}\label{cor:strict}
Fix a rational $q>2$. For each $B$, recognizing $B>q$ on directed
graphs by a c.e.\ test is equivalent to uniform computability of the
real function $G\mapsto B(G)$ on directed graphs. For $B=\beta_F$
or $\lin$ the same equivalence holds if the test is only on
undirected graphs, even with maximum missing degree four at $q=3$.
\end{corollary}
\begin{proof}
A strict lower bound can be recognized from sufficiently accurate
approximations. Conversely, if the fixed test is c.e., the corresponding
equivalence in Theorem~\ref{th:transfer} recognizes $B>r$ for any
rational $r\ge0$. Strict upper bounds $B<s$ can also be enumerated.
For unrestricted codes enumerate finite encoders, using integer
powers to compare with a rational cost. For $\beta_F$ enumerate
normalized fits over the prime subfield, and for $\lin$ enumerate
them over positive prime fields. Run both searches in parallel until
the interval is as small as desired, including zero as a non-strict
lower bound.
\end{proof}

Theorem~\ref{th:main} does not decide either side of
Corollary~\ref{cor:strict}. The transformations also make no promise
that an attaining block length exists in the output when one exists in
the input. The storage and masking arguments explicitly pass to limits.

\section*{Verification and contributions}

The companion
\href{https://github.com/joshnunley/index-threshold/tree/v2.1.0}{\texttt{index-threshold}, version 2.1.0}
uses Lean. The file \texttt{Paper.lean} states the results of this
paper for adjacency matrices of side-information graphs, with rates as
real numbers.
\begin{itemize}
\setlength{\itemsep}{2pt}
\item Theorem~\ref{th:transfer} is proved as stated. For each rational
$q>2$ one primitive recursive map takes the matrix of $G$, the
threshold $r$ and the tolerance, and returns the matrices of $H$ and
$S$.
\item The decidable cases of Theorem~\ref{th:main}, for $q\le2$ and for
missing degree at most three, and Corollary~\ref{cor:strict} are proved
as stated. Lean also proves Brooks' theorem for maximum degree three.
In place of \cite{DSV} it proves that triangle-free graphs of maximum
degree three have fractional chromatic number strictly below three,
which is all that the argument uses.
\item Theorem~\ref{th:main} for $q>2$ and Corollary~\ref{cor:optimal}
are derived from one hypothesis, which is Theorem~2.11 of \cite{KY} with
the definition of a sofic group given there. Lean does not prove that
theorem. It proves everything in Sections~\ref{sec:source}
and~\ref{sec:gap}, so no result of \cite{AN} is assumed.
\end{itemize}
The proofs use the operational definitions, with arbitrary finite
encoders for $\beta$ and arbitrary linear encoders for $\beta_F$. They
include the storage argument, both parts of Lemma~\ref{lem:extract},
the paired blocks with excess, the common choice of rows, the
incidence splitting and the symmetric fractional step. Separate
theorems give the specialization to prime fields and the size formula
at $q=3$. No numerical test is a mathematical premise.

Joshua Nunley directed the research. OpenAI Codex (GPT-6) contributed
extensively to the arguments, literature review, writing and formal
proofs. Claude (Anthropic) wrote Sections~\ref{sec:source}
and~\ref{sec:gap}, following the outline and method of \cite{AN}, and
formalized the remaining statements in Lean (43 of 262 modules),
working in part from the written proofs by Codex, which wrote the other
modules. Model review is separate from human verification.

\begingroup\small\raggedright

\endgroup


\begin{thebibliography}{10}
\setlength{\itemsep}{2pt}
\bibitem{AN}
\texttt{anadim} (GitHub repository).
\emph{Undecidability of Asymptotic Single-Unicast Index Coding Capacity
and Optimality Tests}. Working manuscript, version inspected
21 December 2026.
\href{https://github.com/anadim/information-theory/blob/afdd40a1ec3bff310383716546e023a02926839b/multi-user-channels/index-coding/manuscript/paper.tex}{TeX source at commit \texttt{afdd40a1ec3b}}.
See in particular Extension 10A, Sections 5.7 and 5.8, Appendix A.3, and equations (10b) and (10c).

\bibitem{AK}
F.~Arbabjolfaei and Y.-H.~Kim.
Three stories on a two-sided coin: index coding, locally recoverable
distributed storage, and guessing games on graphs.
\href{https://arxiv.org/abs/1511.01050}{arXiv:1511.01050}, 2015.

\bibitem{BC}
B.~Bukh and C.~Cox.
On a fractional version of Haemers' bound.
\href{https://arxiv.org/abs/1802.00476}{arXiv:1802.00476}, 2018.

\bibitem{Brooks}
R.~L.~Brooks.
On colouring the nodes of a network.
\href{https://doi.org/10.1017/S030500410002168X}{Proc.\ Cambridge Philos.\ Soc.\ 37}, 194--197, 1941.

\bibitem{Chen}
R.~Chen.
Undecidability of bag query containment and unconditional linear
information inequalities.
\href{https://arxiv.org/abs/2612.24918}{arXiv:2612.24918}, 2026.

\bibitem{DSV}
Z.~Dvo\v{r}\'ak, J.-S.~Sereni and J.~Volec.
Subcubic triangle-free graphs have fractional chromatic number at most $14/5$.
\href{https://arxiv.org/abs/1301.5296}{arXiv:1301.5296}, 2013.

\bibitem{Ganz}
D.~Ganz.
Finite attainment and prime spectra in index coding.
\href{https://hexagonmath.org/2612.03101v1}{Hexagon 2612.03101v1}, 2026.

\bibitem{GanzLinear}
D.~Ganz.
One extra symbol in linear index coding.
\href{https://hexagonmath.org/2612.03015v1}{Hexagon 2612.03015v1}, 2026.

\bibitem{GanzField}
D.~Ganz.
Universal inequalities for zero-error codes, Shannon capacity and field bounds.
\href{https://hexagonmath.org/2612.03090v1}{Hexagon 2612.03090v1}, 2026.

\bibitem{Jafar}
S.~A.~Jafar.
Topological interference management through index coding.
\href{https://arxiv.org/abs/1301.3106}{arXiv:1301.3106}, 2013.

\bibitem{KY}
L.~K\"uhne and G.~Yashfe.
On entropic and almost multilinear representability of matroids.
Duke Math.\ J.\ 175 (2026), 1363--1451.
\href{https://arxiv.org/abs/2206.03465v3}{arXiv:2206.03465v3}.

\bibitem{Li}
C.~T.~Li.
Undecidability of network coding, conditional information inequalities,
and conditional independence implication.
\href{https://arxiv.org/abs/2205.11461}{arXiv:2205.11461}, 2022.

\bibitem{LS}
E.~Lubetzky and U.~Stav.
Nonlinear index coding outperforming the linear optimum.
\href{https://doi.org/10.1109/TIT.2009.2023702}{IEEE Trans.\ Inform.\ Theory 55}, 3544--3551, 2009.

\bibitem{MCJ}
H.~Maleki, V.~R.~Cadambe and S.~A.~Jafar.
Index coding -- an interference alignment perspective.
\href{https://arxiv.org/abs/1205.1483}{arXiv:1205.1483}, 2012.

\bibitem{MC}
F.~Mat\'u\v{s} and L.~Csirmaz.
Entropy region and convolution.
\href{https://arxiv.org/abs/1310.5957}{arXiv:1310.5957}, 2013.

\bibitem{Maz}
A.~Mazumdar.
Storage capacity of repairable networks.
\href{https://arxiv.org/abs/1408.4862}{arXiv:1408.4862}, 2014.
\end{thebibliography}
\end{document}